\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp second-order Hausdorff stability for P\'al's inequality in the plane},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\conv}{conv}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{d_{\mathrm H}}
\newcommand{\E}{\mathcal E}
\newcommand{\Sone}{\mathbb S^1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}

\title{Sharp second-order Hausdorff stability for\\
P\'al's inequality in the plane}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
P\'al's inequality states that the equilateral triangle minimizes area
among planar convex bodies of given minimum width. For minimum width one,
we determine the least possible area deficit at prescribed Hausdorff
distance \(\eps\) from the family of equilateral triangles of altitude one.
The deficit is
\(2\eps/(3\sqrt3)+64\eps^2/(9\sqrt3)+o(\eps^2)\)
as \(\eps\) tends to zero. In particular, the ratio of the least
deficit to the distance approaches its limiting value from above.
A family of symmetric kites realizes every
sufficiently small positive distance and attains both coefficients.
We estimate the distance of these kites by optimizing over all translations
and rotations of the comparison triangle. For the lower bound we show
that, along any sequence approaching the sharp linear coefficient, the
area outside a maximum-area inscribed triangle concentrates to first
order along a single side. Width constraints in two directions close to
the normal of this side force an additional area cost. A second-order
estimate for the distance to a translated equilateral triangle then
gives the sharp quadratic term.
\end{abstract}



\section{Introduction}

For a planar convex body \(K\), let \(\abs{K}\) denote its area and
\(w(K)\) its minimum width. P\'al~\cite{Pal1921} proved that
\[
  \abs{K}\ge \frac{w(K)^2}{\sqrt3},
\]
with equality precisely for equilateral triangles. We ask how the least
possible area increases as one moves a prescribed distance away from
this equality class.

Throughout, a convex body is a compact convex subset of \(\R^2\) with
nonempty interior. We normalize \(w(K)=1\). Let \(\E\) be the family of
all closed, filled equilateral triangles of altitude one, in arbitrary
position and orientation. Write
\[
  \alpha(K)=\min_{E\in\E}\HH(K,E),\qquad
  F(\eps)=\inf_{\substack{w(K)=1\\ \alpha(K)=\eps}}
                \left(\abs{K}-\frac1{\sqrt3}\right),
\]
where \(\HH\) is the Euclidean Hausdorff distance.

\begin{theorem}\label{thm:main}
For every sufficiently small \(\eps>0\) there is a planar convex body
of minimum width one with \(\alpha(K)=\eps\). As \(\eps\downarrow0\),
\begin{equation}\label{eq:profile}
  F(\eps)=\frac{2}{3\sqrt3}\eps
           +\frac{64}{9\sqrt3}\eps^2+o(\eps^2).
\end{equation}
Both coefficients are sharp, even if the infimum is restricted to
symmetric kites.
\end{theorem}

Lucardesi and Zucco~\cite[Theorem~1.2, Remark~1.4 and Section~6]{LZ2025}
proved the global estimate
\[
  \abs{K}-\frac1{\sqrt3}\ge \frac{\alpha(K)}{25\sqrt5}
  \qquad (w(K)=1).
\]
They proved that the exponent one is optimal and gave a nonoptimal
constant. Theorem~\ref{thm:main} determines the optimal local coefficient
and the first correction to the linear law. For the related problem
of \(r\)-ball convex bodies, Fodor and Sagmeister
(\href{https://arxiv.org/abs/2606.02882}{arXiv:2606.02882}, 2026,
Theorem~1.2 and Section~5) established the optimal order of Hausdorff
stability in each of the three planes of constant curvature.

It is convenient to put
\[
  a=\frac1{\sqrt3},\qquad D(K)=\sqrt3\,\abs{K}-1.
\]
We first construct kites by adding a fourth vertex at depth \(t\) below
the base of an isosceles triangle. Their normalized deficit and distance
have expansions
\[
  D(K_t)=\frac t3+\frac53t^2+O(t^3),\qquad
  \alpha(K_t)=\frac t2-\frac16t^2+O(t^3).
\]
The lower bound rests on finding a geometric parameter \(t\) for general
bodies that gives the same two estimates in the required directions.
We take a triangle of maximum area in \(K\) and consider the three caps
cut off by its side lines. In Section~\ref{sec:concentration} an equality
analysis of the first variations of area and support functions singles
out one cap. Its depth plays the
role of \(t\). Two slightly tilted supporting strips detect the area
needed near the deepest point of this cap. In Section~\ref{sec:distance}
we use the location of that point to control the distance from the two
base vertices of the comparison triangle to \(K\).

\subsection{Support functions and distance}

Let \(B\) denote the closed unit disk. For a nonempty compact convex set
\(K\) put \(h_K(u)=\max_{z\in K}u\cdot z\). Then
\[
  w(K)=\min_{u\in\Sone}\bigl(h_K(u)+h_K(-u)\bigr).
\]
In particular, when \(w(K)=1\), the range of \(z\mapsto u\cdot z\)
has length at least \(\norm{u}\) for every \(u\in\R^2\).
By separation, \(K\subset L+\rho B\) is equivalent to
\(h_K\le h_L+\rho\) on \(\Sone\). Applying this in both directions gives
\begin{align}
  \HH(K,L)
  &=\min\{\rho\ge0: K\subset L+\rho B,\ L\subset K+\rho B\}
       \notag\\
  &=\max_{u\in\Sone}\abs{h_K(u)-h_L(u)}. \label{eq:support}
\end{align}
Since \(L+\rho B\) is convex, the first inclusion for a polygon \(K\)
can be tested at its vertices. The minimum defining \(\alpha\) exists,
as the rotations form a compact set and a bound on the distance bounds
the translation. The triangle inequality gives
\begin{equation}\label{eq:lip}
  \abs{\alpha(K)-\alpha(L)}\le \HH(K,L).
\end{equation}

\section{Kites of minimum width one}\label{sec:kites}

An isosceles triangle with vertices \((0,y)\) and \((\pm x,0)\)
has both altitudes from the base vertices equal to \(2xy/\sqrt{x^2+y^2}\).
Setting these altitudes equal to one gives, for \(y\) near one,
\begin{equation}\label{eq:g}
  x=g(y):=\frac{y}{\sqrt{4y^2-1}},\qquad
  \sqrt3\,g(1+v)=1-\frac v3+\frac23v^2+O(v^3).
\end{equation}

\begin{proposition}\label{prop:kites}
For \(t\ge0\) sufficiently small let \(y=y(t)\) be the branch through
\(y(0)=1\) determined by
\[
  x=g(y),\qquad y+t=\sqrt{1+t^2/x^2}.
\]
Define
\[
  K_t=\conv\{(0,y),(x,0),(-x,0),(0,-t)\}.
\]
Then \(w(K_t)=1\) and
\begin{align}
  D(K_t)&=\frac t3+\frac53t^2+O(t^3), \label{eq:kite-area}\\
  \alpha(K_t)&=\frac t2-\frac16t^2+O(t^3). \label{eq:kite-dist}
\end{align}
\end{proposition}

\begin{proof}
The derivative with respect to \(y\) of
\(y+t-\sqrt{1+t^2/g(y)^2}\) equals one at \((y,t)=(1,0)\).
The implicit function theorem gives a smooth branch. Using
\(g(1)=a\) and then~\eqref{eq:g} yields
\begin{equation}\label{eq:xy}
  y=1-t+\frac32t^2+O(t^3),\qquad
  \sqrt3\,x=1+\frac t3+\frac16t^2+O(t^3).
\end{equation}
In particular \(\abs{K_t}=x(y+t)\) gives~\eqref{eq:kite-area}.

For \(t>0\) small we have \(y>t\). For each sign \(\sigma=\pm1\)
the functional \(Y+\sigma(y/x)X\) on \(K_t\) ranges from \(-y\)
to \(y\), while \(-Y+\sigma(t/x)X\) ranges from \(-y\) to \(t\).
Thus the widths normal to the upper and lower edges, respectively, are
\[
  \frac{2xy}{\sqrt{x^2+y^2}}=1,\qquad
  \frac{y+t}{\sqrt{1+t^2/x^2}}=1.
\]
A polygon has minimum width in a direction normal to an edge. Indeed,
between consecutive edge normals and their negatives the width is the
projection of a fixed vertex difference onto the rotating unit vector.
Its second derivative with respect to the angle is the negative of
the width, so it has no interior minimum. This proves the width assertion,
including \(t=0\) by continuity.

\medskip
\noindent\emph{An upper bound for the distance.}
For use also in the lower-bound argument, let \(E(H,d)\) be the
equilateral triangle with apex \((H,1-d)\) and base vertices
\((H\pm a,-d)\). Put
\begin{equation}\label{eq:dR}
  d=\frac t2+\frac{t^2}{6},\qquad R=t-d=\frac t2-\frac{t^2}{6}.
\end{equation}
We compare \(K_t\) with \(E(0,d)\). The lowest vertex of the kite
is at distance \(R\) from the triangle, and the top vertex lies inside.
At a base vertex of sign \(\sigma\), the displacement to \((\sigma x,0)\)
is
\[
  z_\sigma=(\sigma at/3,t/2)+O(t^2).
\]
The unit tangent pointing up the sloping edge and its outer unit normal
are \(\tau_\sigma=(-\sigma/2,\sqrt3/2)\) and
\(\nu_\sigma=(\sigma\sqrt3/2,1/2)\). Hence
\begin{equation}\label{eq:projection}
  \tau_\sigma\cdot z_\sigma
     =\left(\frac{\sqrt3}{4}-\frac a6\right)t+O(t^2),\qquad
  \nu_\sigma\cdot z_\sigma=\frac5{12}t+O(t^2).
\end{equation}
The perpendicular foot is in the relative interior of the edge, and
the distance is less than \(R\).

In the reverse direction, the apex of \(E(0,d)\) is above \((0,y)\)
by \(R-(y+t-1)\in[0,R]\). At \(X=\sigma a\) the lower edge of the
kite has depth \(t(x-a)/x=t^2/3+O(t^3)\). The vertical distance from
the corresponding base vertex to that edge is therefore
\(d-t^2/3+O(t^3)=R+O(t^3)\). This explains the choice of \(d\)
in~\eqref{eq:dR}, which balances the two errors at the bottom.
The vertex tests give \(\rho:=\alpha(K_t)\le R+O(t^3)\).

\medskip
\noindent\emph{Optimization over rigid motions.}
Write the base vertices and apex of a minimizing triangle as
\[
  (H+\sigma a\cos\theta,-d'+\sigma a\sin\theta),\qquad
  (H-\sin\theta,-d'+\cos\theta),
\]
respectively. We can label them so that \(H,d',\theta=O(t)\).
Indeed, \eqref{eq:xy} gives \(\HH(K_t,K_0)=O(t)\) by comparing the
four generating points, and the minimizing triangle is also within
\(O(t)\) of \(K_0\). By compactness, its vertices converge after labeling
to the three vertices of \(K_0\). At each limiting vertex choose two
independent unit directions in the interior of its outer normal cone.
The corresponding nearby vertex uniquely maximizes in both directions.
By~\eqref{eq:support} both projections of the vertex displacement are
\(O(t)\), which gives the same bound on its norm. Taking the base
midpoint and the direction of the base gives the claimed rates.

The signed distance of \((0,-t)\) beyond the base line gives
\begin{equation}\label{eq:bottom}
  \rho\ge (t-d')\cos\theta-H\sin\theta .
\end{equation}
Conversely, test each base vertex against the half-plane
\(-Y+\sigma(t/x)X\le t\) containing \(K_t\). Taking the larger
of the two signed distances gives
\begin{equation}\label{eq:corners}
  \rho\sqrt{1+t^2/x^2}
  \ge d'-t+\frac{ta}{x}\cos\theta
        +\left|\frac{tH}{x}-a\sin\theta\right|.
\end{equation}
The upper bound on \(\rho\) and~\eqref{eq:bottom} imply
\(d'\ge t/2-O(t^2)\). Since \(-t+(ta/x)\cos\theta=O(t^2)\),
the absolute value in~\eqref{eq:corners} is \(O(t^2)\).
As \(H=O(t)\), we obtain \(\theta=O(t^2)\). In particular,
\(H\sin\theta=O(t^3)\). Now \(a/x=1-t/3+O(t^2)\), so
\eqref{eq:bottom} and~\eqref{eq:corners} yield
\[
  \rho\ge t-d'-O(t^3),\qquad
  \rho\ge d'-t^2/3-O(t^3).
\]
Averaging proves the lower bound in~\eqref{eq:kite-dist}.
\end{proof}

By~\eqref{eq:lip} the function \(t\mapsto\alpha(K_t)\) is continuous.
It vanishes at zero and, by~\eqref{eq:kite-dist}, exceeds \(\eps\)
at \(t=3\eps\) for all small \(\eps>0\). Thus some \(t\in(0,3\eps)\)
realizes \(\eps\). For any such \(t\), substitution in~\eqref{eq:kite-dist}
and then~\eqref{eq:kite-area} gives
\begin{equation}\label{eq:upper}
  t=2\eps+\frac43\eps^2+O(\eps^3),\qquad
  D(K_t)=\frac23\eps+\frac{64}{9}\eps^2+O(\eps^3).
\end{equation}

\section{A maximum-area triangle and its three caps}\label{sec:triangle}

Consider a sequence of bodies \(K\) of minimum width one with
\(0<\eps=\alpha(K)\to0\). We suppress the sequence index and write
\(D=D(K)\). By a rigid motion place a closest triangle at a fixed
\(E_0\in\E\) with centroid zero. Its inradius is \(1/3\), so
\(h_{E_0}\ge1/3\) on \(\Sone\). It follows from~\eqref{eq:support} that
\[
  (1-3\eps)E_0\subset K\subset(1+3\eps)E_0.
\]
In particular \(D=O(\eps)\).

Choose \(T=\conv\{P_1,P_2,P_3\}\) of maximum area among triangles
with vertices in \(K\). Such a triple exists by compactness. Its
vertices converge, after labeling, to those of \(E_0\). Indeed, each
subsequential limit of the triples spans a triangle contained in \(E_0\)
and of area at least \(\abs{E_0}\) by the inner inclusion. A proper
closed convex subset of \(E_0\) misses a relatively open set of positive
area, so the limit triangle must equal \(E_0\).

\subsection{The area identity and an outer polygon}

Let \(\lambda_i\) denote the affine barycentric coordinates of \(T\),
so that \(z=\sum_i\lambda_i(z)P_i\) and \(\sum_i\lambda_i(z)=1\).
Replacing \(P_i\) by \(z\) multiplies the area by
\(\abs{\lambda_i(z)}\), by the determinant formula. Hence
\begin{equation}\label{eq:bary}
  \abs{\lambda_i(z)}\le1\qquad (z\in K,\ i=1,2,3).
\end{equation}
At most one coordinate can be negative. Denote the altitude at \(P_i\)
by \(y_i=1+\delta_i\) and the opposite side length by \(2x_i\).
Define
\[
  C_i=K\cap\{\lambda_i\le0\},\qquad
  b_i=-y_i\min_K\lambda_i,\qquad s_i=\delta_i+b_i.
\]
Since \(y_i\lambda_i\) is signed distance to the opposite side line,
\(b_i\) is the depth of \(C_i\). By~\eqref{eq:bary} the width normal
to the side is \(y_i+b_i=1+s_i\). In particular \(b_i,s_i\ge0\).
Both tend to zero, since \(y_i\to1\), the side normals converge to
edge normals of \(E_0\), and the directional widths converge uniformly.

Joining the base of \(C_i\) to any deepest point gives a triangle of
area \(x_i b_i\). Put \(e_i=\sqrt3(\abs{C_i}-x_i b_i)\ge0\).
The three caps and \(T\) cover \(K\) with disjoint interiors, whence
\begin{equation}\label{eq:identity}
  D=\sqrt3\,\abs{T}-1+\sum_i\sqrt3\,x_i b_i+\sum_i e_i .
\end{equation}
We also need an outer approximation. For distinct \(i,j,k\) put
\[
  Q_{ij}=P_j+\frac{b_i}{y_i}(P_k-P_i).
\]
At depth \(z\in[0,b_i]\) in \(C_i\) we have \(\lambda_i=-z/y_i\).
The other two coordinates sum to \(1+z/y_i\) and are at most one.
The slice therefore lies between the points
\(P_j+(z/y_i)(P_k-P_i)\) and \(P_k+(z/y_i)(P_j-P_i)\). Thus
\begin{equation}\label{eq:polygon}
  C_i\subset\conv\{P_j,P_k,Q_{ij},Q_{ik}\},\qquad
  K\subset\mathcal P:=\conv\{P_j,Q_{ij}:i\ne j\}.
\end{equation}
In coordinates where \(P_i=(h,y_i)\) and \(P_j,P_k=(\pm x_i,0)\),
we have \(\abs{h}<x_i\) for all sufficiently large sequence indices.
The first inclusion then places the entire cap over its base interval.

\subsection{Dependence on the altitudes}

Near an equilateral triangle, the altitudes determine \(T\) smoothly
up to rigid motion. Indeed, let \(A_0\) be the area of the triangle
with sides \(1/y_i\). The actual sides are \(2\abs{T}/y_i\), giving
\(\abs{T}=4\abs{T}^2 A_0\). The cosine rule and the positive square
root for the height give smooth coordinates with one side horizontal
and its midpoint fixed. Symmetry and the case \(y_1=y_2=y_3=1+v\),
when \(\sqrt3\,\abs{T}=(1+v)^2\), give
\[
  \sqrt3\,\abs{T}=1+\frac23\sum_i\delta_i+O(\norm{\delta}^2).
\]
Set \(M=\sum_i(s_i+b_i)\). Since \(\delta_i=s_i-b_i\) and
\(\sqrt3\,x_i=1+O(M)\), identity~\eqref{eq:identity} becomes
\begin{equation}\label{eq:first}
  D=\frac13\sum_i(2s_i+b_i)+\sum_i e_i+O(M^2).
\end{equation}
As \(M\to0\), the absolute remainder is eventually at most \(M/6\).
Consequently
\begin{equation}\label{eq:control}
  M/6+\sum_i e_i\le D=O(\eps).
\end{equation}

\section{Concentration on one side}\label{sec:concentration}

We next identify the equality directions in a first-order comparison
with an equilateral triangle. The freedom to translate the triangle
will allow us to assign the same bound to the support errors at its
apex and at its base.

\begin{lemma}\label{lem:concentration}
Suppose that along the sequence of Section~\ref{sec:triangle}
\begin{equation}\label{eq:critical}
  D\le\frac23\eps+o(\eps).
\end{equation}
After passage to a subsequence and relabeling,
\begin{equation}\label{eq:concentration}
  t:=b_1\sim2\eps,\qquad b_2+b_3+\sum_i(s_i+e_i)=o(t).
\end{equation}
\end{lemma}

\begin{proof}
Write \(v_j=(2/3)n_j\) for the vertices of \(E_0\), where \(n_j\)
is a unit vector. Keeping \(E_0\) fixed as a reference, move \(K\)
and \(T\) together so that \(T\) has centroid zero and
\[
  \sum_j\det(v_j,P_j)=0,\qquad \sum_j v_j\cdot P_j>0.
\]
This choice of rotation is smooth locally, since the derivative of
the determinant sum under rotation at coincidence is
\(\sum_j\norm{v_j}^2>0\). The motion tends to the identity, and
\(\alpha(K)\) is unchanged.

Fix \(i\) and take axes with \(n_i=(0,1)\). The other vertices of
\(E_0\) are \((\pm a,-1/3)\). To decrease altitude \(i\) by \(u\)
while keeping the other two equal to one, take the isosceles triangle
with apex \((0,1-u)\) and base vertices \((\pm g(1-u),0)\), and
subtract its centroid. By symmetry the resulting vertices satisfy
the rotation condition. From~\eqref{eq:g} their derivatives at \(u=0\)
are \((0,-2/3)\) at the apex and \((\pm a/3,1/3)\) at the base.

Since the decrease in altitude \(i\) is \(b_i-s_i\), we translate
\(E_0\) to the triangle \(W\) with vertices
\[
  W_j=v_j-\frac16\sum_i(b_i-s_i)n_i .
\]
The derivatives just computed give
\begin{equation}\label{eq:linear}
  P_j-W_j=\sum_i(b_i-s_i)V_{ij}+O(M^2),
\end{equation}
where, in the axes for \(i\),
\[
  V_{ii}=(0,-1/2),\qquad
  V_{ij}=(\sigma a/3,1/2)
  \quad\text{if }v_j=(\sigma a,-1/3).
\]
For \(Q_{ij}-W_j\) the only change in the linear part is that the
coefficient of \(b_i\) becomes
\begin{equation}\label{eq:qlinear}
  V_{ij}+v_k-v_i=(-2\sigma a/3,-1/2).
\end{equation}

Let \(u=(u_x,u_y)\in\Sone\) satisfy \(u\cdot v_j=h_{E_0}(u)\).
This includes directions supporting an entire edge. In the axes for
\(i\), the condition at the apex is \(u_y\ge1/2\), and at the base
vertex of sign \(\sigma\) it is
\(\sigma u_x\ge0,\ u_y\le1/2\). At the apex,
\(\abs{u\cdot V_{ii}}\le1/2\) with equality only at \(n_i\).
At a base vertex,
\begin{equation}\label{eq:cone}
  -\frac12\le u\cdot V_{ij}\le\frac5{12}.
\end{equation}
The lower endpoint requires \(u=-n_i\). For the upper endpoint,
the function \((a/3)\sqrt{1-z^2}+z/2\) is increasing on
\([-1,1/2]\) and takes the value \(5/12\) at \(1/2\).
The scalar product of \(u\) with~\eqref{eq:qlinear} is at most \(1/2\),
with equality only at \(-n_i\), since the horizontal term is nonpositive.

By~\eqref{eq:control}, we may pass to a subsequence on which
\[
  b_i/\eps\to B_i,\qquad s_i/\eps\to S_i,\qquad e_i/\eps\to L_i .
\]
Choose \(u_\eps\) realizing \(\HH(K,W)\ge\eps\)
in~\eqref{eq:support}. Pass to a further subsequence so that
\(u_\eps\to u\) and the sign of the support difference is fixed.
If \(h_K(u_\eps)\ge h_W(u_\eps)\), take a maximizing vertex \(Z_j\)
of \(\mathcal P\) in~\eqref{eq:polygon}, either \(P_j\) or
some \(Q_{ij}\). If the reverse inequality holds, take a maximizing
\(W_j\) and use \(P_j\in K\). The respective bounds are
\[
  \eps\le u_\eps\cdot(Z_j-W_j)
  \qquad\text{or}\qquad
  \eps\le u_\eps\cdot(W_j-P_j).
\]
We may keep the labels fixed along a subsequence. In both cases
\(u\cdot v_j=h_{E_0}(u)\), since \(\mathcal P,W\to E_0\)
and the selected maximizing vertex tends to \(v_j\).
Dividing by \(\eps\) and using~\eqref{eq:linear}--\eqref{eq:cone}
gives
\[
  1\le\frac12\sum_i(B_i+S_i).
\]
Only the first sign uses~\eqref{eq:qlinear}, so its one-sided estimate
suffices. Equality requires \(u\in\{n_i,-n_i\}\) for each \(B_i>0\),
since each such coefficient must attain \(1/2\) in the chosen sign.

Finally, \eqref{eq:first} and~\eqref{eq:critical} give
\[
  2\ge\sum_i(B_i+2S_i)+3\sum_i L_i
    \ge\sum_i(B_i+S_i)\ge2.
\]
Thus all \(S_i,L_i\) vanish. The pairs \(\{n_i,-n_i\}\) are disjoint
for different \(i\), so exactly one \(B_i\) is positive and it equals
two. This proves~\eqref{eq:concentration}.
\end{proof}

\section{The cost of two tilted widths}\label{sec:tilt}

Assume~\eqref{eq:concentration} for the remainder of the geometric
argument. In suitable coordinates we write
\[
  P_1=(h,y),\qquad P_2=(x,0),\qquad P_3=(-x,0).
\]
Put \(x=x_1\), \(s=s_1\) and \(e=e_1\), so that \(y=1-t+s\).
If we set \(\delta_2=\delta_3=0\) while keeping \(y\) fixed, the
triangle becomes isosceles with half-base \(g(y)\). Smooth dependence
on the altitudes, \(\delta_2,\delta_3=o(t)\), and~\eqref{eq:g} give
\begin{equation}\label{eq:shape}
  h=o(t),\qquad x=a(1+t/3)+o(t).
\end{equation}

The vertical width is \(1+s\). If \(s\) is small, the widths in nearby
directions force the cap to contain more than the triangle obtained
by joining a deepest point to the base. We quantify this trade-off
using the excess \(e\) from~\eqref{eq:identity}.

\begin{lemma}\label{lem:cap}
For every choice of a deepest point \((xp,-t)\) of \(C_1\) one has
\(p=o(1)\). Moreover,
\begin{equation}\label{eq:cost}
  \liminf\frac{s+e}{t^2}\ge\frac32 .
\end{equation}
\end{lemma}

\begin{proof}
Write the points of \(C_1\) as \((xu,-f)\), where
\(-1\le u\le1\) by~\eqref{eq:polygon} and \(0\le f\le t\).
Fix a deepest point \(A=(xp,-t)\). For fixed \(0<r<1\) and
\(\sigma=\pm1\), put
\[
  q=\frac{rt}{x},\qquad
  H_\sigma=\max_{(xu,-f)\in C_1}(f+\sigma rt u).
\]
We first show that
\begin{equation}\label{eq:tilt}
  H_\sigma\ge t-s+\frac32r^2t^2+o(t^2).
\end{equation}
Indeed, consider the maximum of \(Y-\sigma qX\) on \(K\).
Of the vertices in~\eqref{eq:polygon}, only \(P_1,Q_{21},Q_{31}\)
can maximize this functional on \(\mathcal P\) for small \(t\), as
the others converge to the base. All three have \(Y=y\) and
\(X=h+o(t)\) by~\eqref{eq:concentration}. Since \(P_1\in K\)
and \(q=O(t)\), the maximum on \(K\) is \(y-\sigma qh+o(t^2)\).
The width condition and~\eqref{eq:shape} imply
\begin{align*}
  \max_K(-Y+\sigma qX)
   &\ge\sqrt{1+q^2}-y+\sigma qh+o(t^2)\\
   &=t-s+\frac32r^2t^2+o(t^2).
\end{align*}
On \(K\cap\{Y\ge0\}\) the functional is at most \(rt(1+o(1))\),
as \(\abs{X}\le x+o(1)\). Since \(r<1\) and \(s=o(t)\), the maximum
lies in \(C_1\). This proves~\eqref{eq:tilt}.

Choose \(A_\sigma=(xu_\sigma,-f_\sigma)\) realizing \(H_\sigma\).
Set
\[
  \ell_\sigma=\sigma(u_\sigma-p),\qquad
  m_\sigma=t-f_\sigma,\qquad
  G_\sigma=H_\sigma-(t+\sigma rt p)=rt\ell_\sigma-m_\sigma .
\]
Comparison with \(A\) gives \(G_\sigma\ge0\), hence
\(\ell_\sigma\ge0\) and \(0\le m_\sigma\le rt\ell_\sigma\).

Let \(B_\sigma=(\sigma x,0)\). Besides the triangle
\(AB_+B_-\) of area \(xt\), the cap contains the triangles
\(AB_\sigma A_\sigma\). To measure their contribution, compute
\begin{equation}\label{eq:det}
  -\sigma\det(B_\sigma-A,A_\sigma-A)
     =x\bigl[t\ell_\sigma-(1-\sigma p)m_\sigma\bigr].
\end{equation}
With \(A_\sigma\) replaced by \(B_{-\sigma}\) the left side equals
\(-2xt\). Thus a positive value in~\eqref{eq:det} places the added
triangle outside \(AB_+B_-\) across the edge \(AB_\sigma\).
If \(r(1+\abs{p})\le1\), then the bracket in~\eqref{eq:det}
is at least \(G_\sigma\), since
\[
  (1-r)t\ell_\sigma+\sigma p m_\sigma
    \ge (1-r-r\abs{p})t\ell_\sigma\ge0 .
\]
The two added triangles lie in opposite closed half-planes bounded
by \(X=xp\), because \(u_-\le p\le u_+\). Their areas can therefore
be added, also when a triangle degenerates. Thus whenever
\(r(1+\abs{p})\le1\) we obtain
\begin{equation}\label{eq:gain}
  e\ge\frac{\sqrt3\,x}{2}(G_++G_-)
   =\frac{\sqrt3\,x}{2}(H_++H_--2t).
\end{equation}

First take \(r=1/3\), which satisfies the condition for all \(p\).
As \(e=o(t)\), both \(G_\sigma=o(t)\). By~\eqref{eq:tilt},
\[
  t+\sigma rt p=H_\sigma-G_\sigma\ge t-o(t)
\]
for both signs. This forces \(p=o(1)\) for any choice of \(A\).
Now each fixed \(r\in(0,1)\) satisfies the condition in~\eqref{eq:gain}
eventually. Combining~\eqref{eq:tilt} and~\eqref{eq:gain} gives
\[
  e\ge\sqrt3\,x\left(-s+\frac32r^2t^2+o(t^2)\right)
     =-s+\frac32r^2t^2+o(t^2),
\]
where \(\sqrt3\,x=1+O(t)\) and \(s=o(t)\). Taking the lower limit
of \((s+e)/t^2\) for fixed \(r\) and then letting \(r\uparrow1\)
proves~\eqref{eq:cost}.
\end{proof}

\begin{corollary}\label{cor:area}
Under~\eqref{eq:concentration},
\[
  D\ge\frac t3+\frac53t^2+o(t^2).
\]
\end{corollary}

\begin{proof}
The smooth part of~\eqref{eq:identity},
\(\sqrt3\,\abs{T}-1+\sum_i\sqrt3\,x_i b_i\), is a function of
the six variables \(b_i,s_i\). Its linear part is given
by~\eqref{eq:first}. In its quadratic part every monomial other than
\(b_1^2\) is \(o(t^2)\) by~\eqref{eq:concentration}. On the line
where only \(b_1=t\) varies the smooth part equals
\[
  \sqrt3\,g(1-t)\bigl((1-t)+t\bigr)-1
      =\frac t3+\frac23t^2+O(t^3).
\]
Keeping all linear terms, we obtain
\[
  D=\frac t3+\frac23t^2+\frac{2s}{3}+e
    +\sum_{i=2,3}\left(\frac{2s_i+b_i}{3}+e_i\right)+o(t^2).
\]
The terms in the sum are nonnegative, and
\(2s/3+e=2(s+e)/3+e/3\). Lemma~\ref{lem:cap} gives the assertion.
\end{proof}

\section{Distance to a translated triangle}\label{sec:distance}

The comparison used for the kites extends to \(K\) after translating
the triangle horizontally by the abscissa of \(P_1\). The location
of a deepest point, obtained in Lemma~\ref{lem:cap}, suffices to
control the error at the two base vertices to second order.

\begin{lemma}\label{lem:compare}
Under~\eqref{eq:concentration}, use the coordinates of
Section~\ref{sec:tilt} and put \(E=E(h,d)\) with \(d,R\) as
in~\eqref{eq:dR}. Then
\begin{equation}\label{eq:compare}
  \eps\le\HH(K,E)\le R+o(t^2)
      =\frac t2-\frac{t^2}{6}+o(t^2).
\end{equation}
\end{lemma}

\begin{proof}
We first bound the distance to \(E\) of each vertex
in~\eqref{eq:polygon}. The points \(Q_{12},Q_{13}\) have height
\(-t\) and horizontal coordinates
\[
  \sigma x+\frac{t}{y}(-\sigma x-h)
      =\sigma a(1-2t/3)+o(t),\qquad \sigma=\pm1,
\]
by~\eqref{eq:shape}. As \(h=o(t)\), these lie between \(h-a\)
and \(h+a\). Both points have distance \(R\) to \(E\).

Each remaining point in the generating set of \(\mathcal P\) is
a \(P_j\) or differs from one by \(o(t)\). The point \(P_1\)
lies inside \(E\), directly below the apex by \(R-s=t/2+o(t)>0\).
For \(P_j=(\sigma x,0)\), the displacement from \((h+\sigma a,-d)\)
is \((\sigma at/3,t/2)+o(t)\). The projections
in~\eqref{eq:projection} therefore hold with errors \(o(t)\).
The perpendicular foot is on the sloping edge and the distance is
\(5t/12+o(t)\). Since the distance to \(E\) is \(1\)-Lipschitz,
all these bounds remain below \(R\) after the \(o(t)\) perturbations.
Convexity yields \(K\subset E+RB\) for small \(t\).

For the reverse inclusion the apex of \(E\) is within \(R-s\le R\)
of \(P_1\). Choose a deepest point \((xp,-t)\) of \(C_1\).
By~\eqref{eq:shape} and \(p=o(1)\), the abscissa \(h+\sigma a\)
lies strictly between \(\sigma x\) and \(xp\). At that abscissa the
segment from \((\sigma x,0)\) to \((xp,-t)\) has depth
\[
  t\,\frac{x-a-\sigma h}{x(1-\sigma p)}
       =\frac{t^2}{3}+o(t^2).
\]
The segment is contained in \(K\). Thus each base vertex of \(E\)
is within \(d-t^2/3+o(t^2)=R+o(t^2)\) of \(K\).
This gives the second inclusion and proves~\eqref{eq:compare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We claim that along every sequence with \(w(K)=1\) and
\(0<\eps=\alpha(K)\to0\),
\begin{equation}\label{eq:liminf}
  \liminf\frac{D(K)-2\eps/3}{\eps^2}\ge\frac{64}{9}.
\end{equation}
Otherwise, on some subsequence the quotient is bounded above by
\(64/9-\eta\) for a fixed \(\eta>0\). This implies~\eqref{eq:critical},
so Lemma~\ref{lem:concentration} gives a further subsequence
satisfying~\eqref{eq:concentration}. By Lemma~\ref{lem:compare}
and \(t\sim2\eps\),
\[
  t\ge 2\eps+\frac{t^2}{3}+o(t^2)
    =2\eps+\frac43\eps^2+o(\eps^2).
\]
Corollary~\ref{cor:area} now gives
\begin{align*}
  D(K)&\ge\frac t3+\frac53t^2+o(t^2)\\
      &\ge\frac23\eps+\left(\frac49+\frac{20}{3}\right)\eps^2
             +o(\eps^2),
\end{align*}
contradicting the choice of subsequence. This proves~\eqref{eq:liminf}.

Section~\ref{sec:kites} gives feasibility at every sufficiently small
positive distance. Along any sequence of such distances choose bodies
whose area deficits are at most \(F(\eps)+\eps^3\). Applying
\eqref{eq:liminf} to these bodies gives the lower bound for
\(\sqrt3\,F(\eps)\). The matching upper bound~\eqref{eq:upper}
holds within the family of symmetric kites. Dividing by \(\sqrt3\)
proves~\eqref{eq:profile} and both sharpness assertions.
\end{proof}

\section{Further questions}

Theorem~\ref{thm:main} determines the behavior of \(F(\eps)/\eps\)
near zero. The positive quadratic coefficient implies that this ratio
is strictly larger than \(2/(3\sqrt3)\) for all sufficiently small
positive \(\eps\). The optimal constant in a global linear inequality
is the infimum of the ratio over \emph{all} feasible positive distances.
Does it equal the limit at zero? A second question is whether the kites
of Proposition~\ref{prop:kites} minimize area exactly at each sufficiently
small prescribed distance.

\section*{Statements and Declarations}
\noindent\textbf{Data availability.}
The proof is self-contained and requires no empirical data.

\bibliographystyle{plain}
\bibliography{refs}

@article{Pal1921,
  author  = {P{\'a}l, Julius},
  title   = {Ein {Minimumproblem} f{\"u}r {Ovale}},
  journal = {Mathematische Annalen},
  volume  = {83},
  pages   = {311--319},
  year    = {1921},
  doi     = {10.1007/BF01458387},
  note    = {\url{https://doi.org/10.1007/BF01458387}}
}

@article{LZ2025,
  author  = {Lucardesi, Ilaria and Zucco, Davide},
  title   = {Three quantitative versions of the {P{\'a}l} inequality},
  journal = {The Journal of Geometric Analysis},
  volume  = {35},
  year    = {2025},
  eid     = {102},
  doi     = {10.1007/s12220-025-01931-7},
  note    = {Article 102. \url{https://doi.org/10.1007/s12220-025-01931-7}}
}
\end{document}